\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm,top=22mm,bottom=23mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,fancyhdr}
\usepackage[hidelinks,pdftitle={Pairing terms of equal least common multiple in an interval sieve},pdfauthor={Ke Yu}]{hyperref}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\ce}[1]{\lceil #1\rceil}
\newcommand{\ind}{\mathbf 1}
\newcommand{\topic}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newtheorem*{thm}{Theorem}
\allowdisplaybreaks[1]
\begin{document}
\begin{center}
{\Large\bfseries Pairing terms of equal least common multiple\\[3pt] in an interval sieve}\\[7pt]
Ke Yu \quad $\cdot$ \quad 21 December 2026
\end{center}
\begin{thm}
For all sufficiently large integers $N$, if $\mathcal A$ lies in $N$ consecutive
integers and misses a residue class modulo each prime, then
\[
 |\mathcal A|\le\frac{2N}{\log N+4.50}.
\]
For all sufficiently large real $h$, uniformly in real $x$, the number of positive
primes in $(x,x+h]$ is at most $2h/(\log h+4.50)$.
\end{thm}
In particular, if $H(k)$ denotes the least diameter of an admissible
set of $k$ integers, then for all sufficiently large $k$,
\[
 H(k)>\frac{k}{2}\big(\log k+\log\log k+4.50-\log 2\big).
\]
Indeed $N=H(k)+1\ge k$, and the first bound gives
$N\ge(k/2)(\log k+4.50)$. Insert this in $\log N$ and use
$(k/2)\log(1+4.50/\log k)>1$ for large $k$.

The key saving comes from keeping the sign of two contributions to the
same progression until their coefficients have been added. We first combine
twelve scales, then evaluate the contribution of a single large prime
separately before applying a fractional moment to the remaining terms.
A finite computation of coprime counts gives the remaining width estimate. For context, Ramar\'e and Schlage-Puchta
\cite[Theorem 1.1, p.~351]{RS} give the shift $3.53$ for prime intervals
of sufficiently large length with starting point at least one.
We give no explicit threshold and make no priority claim. Logarithms are natural
unless a base is shown.

\section{The square and the pairing}
Compress the permitted parity by writing the integers as $2n+\epsilon$.
The resulting set fits in an interval $I$ of $M=\ce{N/2}$ integers and
still misses one chosen class at each odd prime. Fix
\[
 f=2q=\prod_{p\le139}p,\quad a=\varphi(f)/f,\quad
 \tau=15/32,\quad z=\sqrt{M/\tau},\quad z_i=u_i z .
\]
Use finitely many fixed $u_i>0$, $c_i\ge0$, $\sum_i c_i=1$.
Sieve indices $r,s,d,e$ are squarefree and prime to $f$. With $\sigma$ the divisor sum, put
\begin{align*}
 \rho(r)&=\mu^2(r)\ind_{(r,f)=1}/\varphi(r),&
 V_i(y)&=(1-y/z_i)_+,& F_i(r)&=\rho(r)V_i(\sigma(r)),\\
 G_i&=\sum_r F_i(r),& H_i&=\sum_r \sigma(r)F_i(r),&
 A_i(d)&=\mu(d)d\sum_{d\mid r} F_i(r).
\end{align*}
Here the last sum runs over multiples of $d$. Thus $\sum_d|A_i(d)|=H_i$.
Set $G=\sum_i c_iG_i$, $\lambda_d=\sum_i c_iA_i(d)/G$. For large $N$,
$\lambda_1=1$ and active $d$ are below $\max z_i$.
Combine the chosen classes by CRT into $b_d\bmod d$ and $b_q\bmod q$. Then
\[
 G^2|\mathcal A|\le G^2\sum_{\substack{n\in I\\(n-b_q,q)=1}}
 \left(\sum_{d:\,n\equiv b_d\bmod d}\lambda_d\right)^2
 =\sum_{i,j}c_ic_j\sum_{d,e} A_i(d)A_j(e)C([d,e]).
\]
Each compressed point contributes one to the square.
The count $C(D)$ uses $b_D\bmod D$ and the same coprimality test.
There are $\fl{M/D}$ or $\fl{M/D}+1$ candidate positions. Inverting $D$
modulo $q$ turns the test into coprimality on consecutive integers.

Let $L_R(k),U_R(k)$ denote the least and greatest coprime counts in $k$
positions modulo $R$, and $W_R(k)=U_R(k+1)-L_R(k)$. For $y=M/D$, $k=\fl y$,
\[
 C(D)=2ay+J(y)+T(D),\quad
 J(y)=\tfrac12(L_q(k)+U_q(k+1))-2ay,\quad |T(D)|\le W_q(k)/2 .
\]
Indeed $\varphi(q)/q=2a$, so $J$ is bounded and $q$-periodic.

\topic{Identical progressions}
Fix $e>1$ and its least prime factor $p$. Pair every $pd_0$ with $d_0$
for $p\nmid d_0$. These pairs are disjoint, have equal lcm with $e$, and
the two nonzero signs are opposite. Splitting multiples according to $p$ gives
\[
 |A_i(d_0)|-|A_i(pd_0)|=
 d_0\sum_{\substack{d_0\mid r\\p\nmid r}}\rho(r)
 [V_i(\sigma(r))-V_i((p+1)\sigma(r))]\ge0 .
\]
Hence the absolute coefficient after addition is this difference times
$|A_j(e)|$. For \emph{any} bounded $w\ge W_q$, multiplication of that
nonnegative quantity by $w(k)/2$ is safe. On expanding the difference,
\begin{equation}\label{pair}
 \left|\sum_{d,e} A_i(d)A_j(e)T([d,e])\right|
 \le \tfrac12\sum_{d,e}|A_i(d)A_j(e)|(1-2I_{de})w(\fl{M/[d,e]}),
\end{equation}
where $I_{de}$ marks $e>1$ with its least factor dividing $d$.
This also covers $e=1$ without pairing. The common argument of $w$ is essential.

\topic{Main term}
Summing $\mu(d)$ over $r\mid d\mid s$ gives
$\sum_{d:\,r\mid d} A_i(d)/d=\mu(r)F_i(r)$.
Expanding $(d,e)=\sum_{r\mid(d,e)}\varphi(r)$ yields, for $u_i\le u_j$,
\begin{equation}\label{main}
 \sum_{d,e}\frac{A_i(d)A_j(e)}{[d,e]}
 =\sum_r \rho(r)V_i(\sigma(r))V_j(\sigma(r))=G_i-H_i/z_j .
\end{equation}

\section{The signed limit}
For any fixed pattern of divisibility by finitely many primes outside $f$,
$r\rho(r)$ restricted to the pattern has mean $a$ times its probability
under independent choices with inclusion probabilities $1/p$.
Multiplying also by $\mu(r)$ gives mean zero. Here are details including the
constant needed below. Factor the two sequences by Dirichlet convolution
as $1*g$ and $\mu*g_-$ respectively. With $X=p^{-s}$ the unrestricted
local factors of the remainders outside $f$ are
\[
 (1-X)(1+pX/(p-1)),\qquad (1-pX/(p-1))/(1-X).
\]
The factors $1-X$ and $(1-X)^{-1}$ in these two expressions remain
in place. In $1\pm pX/(p-1)$ keep just the prescribed term at a marked
prime, and keep only $1$ at primes dividing $f$. Both remainder series converge
absolutely with a log weight at $s=1$ (free local errors $O(p^{-2}\log p)$
with the weight). The first product at one gives the stated mean.
Convolution, dominated convergence and $\sum_{n\le x}\mu(n)=o(x)$
give both assertions. Without marks, summing $1*g$ with weight $1/r$
and using the harmonic sum gives
\[
 \sum_{r\le x}\rho(r)=a(\log x+C_f)+o(1),\quad
 C_f=\gamma+\sum_p\frac{\log p}{p(p-1)}+\sum_{p\mid f}\frac{\log p}p .
\]
Indeed the constant is $\gamma$ plus the logarithmic derivative of the
first remainder series at one. For example the derivative contributed by a free prime is
$\log p/(p(p-1))$, while a prime dividing $f$ contributes
$\log p/(p-1)$. Splitting into finitely many patterns does not alter
the sum of the constant terms, which is $aC_f$.

Replace $\sigma(r)/r$ by its product over primes $\le P$.
For a Lipschitz function $F$ vanishing above one, the total error in
$\sum_r\rho(r)F(\sigma(r)/Z)$, even with factors of modulus at most one, is
\[
 \le\frac{\mathrm{Lip}(F)}Z\sum_{r\le Z}r\rho(r)
       \sum_{\substack{d\mid r\\d>P}}1/d
 \ll_f\mathrm{Lip}(F)\sum_{d>P}\rho(d)/d=o_P(1).
\]
Use $r=dm$ and $\sum_{m\le x}m\rho(m)\ll_f x$.
In a pattern with truncated product $b$, the tent uses cutoff $Z/b$.
Integrating the harmonic sum up to this cutoff and dividing by it
subtracts one from the logarithm. Averaging $\log b$ and letting $P\to\infty$ gives
\begin{equation}\label{means}
 G_i=a(\log z_i+D_f-1)+o(1),\quad
 D_f=C_f-\sum_{p\nmid f}\frac{\log(1+1/p)}p,\qquad H_i\sim az_i/2 .
\end{equation}
For the last assertion take $F(x)=x(1-x)_+\psi(x)$.
For fixed $b$ the factor $b/Z$ cancels the change in scale in the mean
of $r\rho(r)$, giving the pattern mean times $\int_0^1(1-x)\psi(x)\,dx$,
or zero with $\mu(r)$. Lipschitz approximation extends this to continuous $\psi$.

Draw $r$ with mass $\sigma(r)F_i(r)/H_i$, then $d\mid r$ with probability
$d/\sigma(r)$. The marginal is $|A_i(d)|/H_i$.
Thus $X_1=\sigma(r)/z_i$ tends to density $2(1-x)$ on $(0,1)$,
independent of the finite patterns and the independent fair sign $\mu(r)$.
Each $p\mid r$ enters $d$ independently with probability $p/(p+1)$.
Draw $s,e,X_2$ independently at scale $j$. With $t=\tau/(u_i u_j)$,
\[
 M/[d,e]=tY_z/(X_1X_2),\qquad Y_z=\sigma(r)\sigma(s)/[d,e].
\]
For each $p>139$ the limiting probabilities of absence, selection and
omission (in $r/d$) are $A=1-1/p$, $B=1/(p+1)$, $C=B/p$.
Combining the two sides gives independent local factors for $Y=\prod_{p>139} Y_p$ as follows.
\begin{equation}\label{law}
\begin{array}{c|ccccc}
 Y_p&1&(p+1)/p&p+1&(p+1)^2/p&(p+1)^2\\
 \Prb&A^2&2AB&2AC&B^2+2BC&C^2
\end{array}
\end{equation}

Uniformly for large $z$, $\Prb(p\mid r)\ll_f 1/p$. Indeed in $H_i$
the part divisible by $p$ is $(p+1)/(p-1)$ times the same sum with
$p$ excluded and cutoff $z_i/(p+1)$, bounded by a constant times this
cutoff by \eqref{means} and positivity. Thus beyond $P$ the probability of
any omission or double selection is $O_f(\sum_{p>P}p^{-2})$.
The expected log contribution of the first two columns has the same tail bound.
These estimates hold also in the limit, so $Y$ is finite almost surely.
For fixed $P$, the truncated $\log Y_z$ is a function of the finitely
many choices up to $P$. Off the exceptional event just estimated,
the difference from the full logarithm tends to zero in probability
as $P$ increases, uniformly in large $z$, by Markov's inequality.
This proves joint convergence of $\log Y_z$ with the two continuous
variables and any finite marks. Keep $\mu(r)$
intact and truncate only $\mu(r/d)$, with error probability bounded by
the omission tail. Hence $\mu(d)=\mu(r)\mu(r/d)$ and likewise $\mu(e)$
have independent fair signs in the limit, independently of the
limiting argument. More precisely, on any fixed truncation the two
multipliers $\mu(r/d),\mu(s/e)$ formed from the truncated omissions are
signs determined by the finite choices. Multiplication by them preserves
the conditional uniform distribution of the two limiting signs.
We reuse $X_1,X_2$ for the limiting variables.
As $tY/(X_1X_2)$ has no atoms, the jumps of $J$ cause no problem.
The signed $J$ sum divided by $H_iH_j$ therefore tends to zero.

\section{The denominator and the saving}
For bounded sequences $F$ put $R_F(s)=\E F(\fl{s/(X_1X_2)})$.
Take $W_q\le w\le\Omega$ as constructed below and let
$m(k)=\min_{n\ge k}w(n)$. Retain in \eqref{pair} only the marks with
least factor $p\le100000$. They are disjoint with limiting probabilities
\[
 \pi'_p=(p+1)^{-2}\prod_{139<r<p,\ r\ {\rm prime}}\frac r{r+1}.
\]
On such a mark $Y_p=y_p=(p+1)^2/p$ and all other factors are at least one.
Thus for any $0<b(p)\le y_p$, a valid upper bound for the limiting
full width cost (or its limsup) is
\begin{equation}\label{cost}
 \E R_w(tY)-2\sum_{139<p\le100000}\pi'_p R_m(tb(p)).
\end{equation}
Indeed the finite marks converge jointly, and on each mark
$w(\fl{tY/(X_1X_2)})\ge m(\fl{tb(p)/(X_1X_2)})$.
This compares two values within the chosen envelope. No lower bound on
$W_q$ by $m$ is required.

Choose any upper bound $U(t)$ for \eqref{cost}. Write $u=\min(u_i,u_j)$,
$v=\max(u_i,u_j)$, $T_0=\log z+D_f$ and $\alpha=\sum_i c_i(\log u_i-1)$.
After division by $2a^2M$ the half width term is
$H_iH_j U(t)/(4a^2M)=U(t)/(16t)+o(1)$. Hence by \eqref{main} and \eqref{means},
\[
 |\mathcal A|\le 2M\frac{T_0+\beta+o(1)}{(T_0+\alpha+o(1))^2},\qquad
 \beta=\sum_{i,j}c_ic_j\left(\log u-1-\frac u{2v}+\frac{U(t)}{16t}\right).
\]
The reciprocal fraction is $T_0+2\alpha-\beta+o(1)$.
Using $2M=N+O(1)$ and symmetrizing $2\alpha$ gives
\begin{equation}\label{shift}
\begin{aligned}
 |\mathcal A|&\le 2N/(\log N+\delta+o(1)),\\
 \delta&=2D_f-\log(2\tau)+
 \sum_{i,j}c_ic_j\left(2\log v-2+u/v-\frac{U(t)}{8t}\right).
\end{aligned}
\end{equation}
All errors are uniform in the interval and the chosen classes.

\section{Separating the single-prime terms}
We use a nondecreasing envelope $w$, so $m=w$ in \eqref{cost}. Take
$b(p)=p+1$. The twelve scale parameters are
\[
\setlength{\arraycolsep}{3.7pt}
\begin{array}{c|rrrrrrrrrrrr}
10^6u_i&1&20&118&458&1506&4497&12500&32778&84082&202190&506887&1225453\\
10^3c_i&4&9&16&23&32&49&61&75&89&102&137&403
\end{array}
\]
Write $t_{ij}=\tau/(u_i u_j)$, $z_{ij}=c_ic_j/(8t_{ij})$ and
$g(x)=\sum_{i,j}z_{ij}R_w(t_{ij}x)$. Put $\mathcal P=\{p:139<p\le100000\}$.
Here and below $p$ denotes a prime. By \eqref{cost} the total charge to
subtract in \eqref{shift} can be taken to be
\begin{equation}\label{pooled}
 \E g(Y)-2\sum_{p\in\mathcal P}\pi'_p g(p+1).
\end{equation}

\topic{A change of measure}
Condition on $X_2$ and change variables $X_1=s/v$. For $s>0$,
\[
 R_w(s)/s=\E_{X_2}\int_0^\infty
      w(\fl{v/X_2})\,2(1-s/v)_+\,dv/v^2.
\]
This decreases weakly with $s$, so $g(yx)\le y g(x)$ for $y\ge1$, $x>0$.
First take the product $Y$ only over $139<p\le P$, where $P\ge100000$.
In the five columns of \eqref{law} replace the multiplier by
$Z_p=1,1,p+1,p+1,(p+1)^2$, respectively. Put $Z=\prod Z_p$.
Weight each outcome by $Y/Z\ge1$. Then the integral of $g(Z)$ against
this finite measure bounds $\E g(Y)$ from above. At $1,p+1,(p+1)^2$
the local masses are respectively
\[
 a_p=1-p^{-2},\quad \frac{3}{p(p+1)},\quad \frac{1}{p^2(p+1)^2}.
\]
Write $A_P=\prod_{139<p\le P}a_p$ and $b_p=3/(p(p+1)a_p)$.
The mass at one is $A_P$. For $p\in\mathcal P$, the outcome with
$Z_p=p+1$ and all other factors one has mass $A_P b_p$.
These outcomes are disjoint. On every remaining outcome $Z\ge150^2$,
since a factor outside $\mathcal P$ exceeds $100000$.

\topic{A moment for the remaining outcomes}
Take $\theta=4/9$ and $s=2-\theta=14/9$. The finite checks of
Sections~\ref{sec:wheel} and~\ref{sec:eval} give
\begin{equation}\label{data}
 g(1)\le 2.707793,\qquad R_w(v)\le 148v^\theta\quad(v\ge6750).
\end{equation}
Every $t_{ij}\ge3/10$. Thus $g(x)\le G_{\rm res}x^\theta$ for $x\ge150^2$, since
\[
 148\sum_{i,j}z_{ij}t_{ij}^\theta
 =148\,\frac{\tau^{\theta-1}}8\left(\sum_i c_i u_i^{1-\theta}\right)^2
 \le11.182093<G_{\rm res},\qquad G_{\rm res}=11.2 .
\]
For the moment of $Z$ put $v_p=(p+1)^{\theta-1}/p$ and $r=p^{-s}$.
We have $v_p\le r$, $p^{-2}\le r$ and $a_p\ge3/4$, whence
\[
 a_p+3v_p+v_p^2\le a_p(1+3r+6r^2)\le a_p(1-r)^{-3}.
\]
Indeed $3r/p^2\le3r^2$ and $6a_p-1\ge7/2$. For the second inequality
expand $(1+r+r^2)^3$. By the Euler product the $\theta$-moment is at most
\[
 A_P X,\qquad X=\left(\zeta(s)\prod_{p\le139}(1-p^{-s})\right)^3
 \le 1.0531.
\]
The last inequality uses
$\zeta(s)\le\sum_{n=1}^{2048}n^{-s}+(9/5)2048^{-5/9}$.

\topic{Accounting for the subtractions}
Put $B_*=\sum_{p\in\mathcal P} b_p(p+1)^\theta$ and $A_*=0.99886$.
Subtracting the moments of the outcomes already separated gives
$A_P(X-1-B_*)$ as an upper bound for the remaining moment.
In particular $X-1-B_*\ge0$. We have $A_P\le A_{100000}\le A_*$.
Using nonnegativity of $g$, an upper bound for the truncated charge is
\begin{equation}\label{momentbound}
 A_*\{g(1)+G_{\rm res}(X-1-B_*)\}+\sum_{p\in\mathcal P}
      (A_* b_p-2\pi'_p)g(p+1).
\end{equation}
The latter coefficients are nonnegative, as
$A_* b_p\ge 2/(p+1)^2\ge 2\pi'_p$.
The limit $P\to\infty$ is legitimate by bounded convergence,
since $Y$ converges almost surely and $R_w$ is bounded and continuous
on the positive axis by atomlessness. The subtracted sum is fixed.

The computation below gives $B_*\ge0.050933$ and a bound of $0.185832$
on the last sum in \eqref{momentbound}. Hence \eqref{pooled} is at most
\begin{equation}\label{fee}
 0.99886\{2.707793+11.2(0.0531-0.050933)\}+0.185832
 =2.914780847724 .
\end{equation}

\section{A width envelope with a fixed initial residue}\label{sec:wheel}
Write $C_R(a,k)$ for the number of integers coprime to $R$ in
$[a,a+k)$, with $a,k$ integral and $k\ge0$.
Set $Q=3\cdot5\cdot7\cdot11\cdot13\cdot17=255255$ and $B_0=8700$.
The 27 steps adjoin the successive primes $19,\ldots,139$.
At each stage $R$ is a multiple of $Q$. We keep track of the initial
residue $a\bmod Q$ throughout, including after $R$ has become very large.

\topic{Short windows}
For $0\le k\le B_0$ store integer bounds
\[
 \ell_R(a,k)\le C_R(b,k)\le h_R(a,k)\qquad (b\equiv a\bmod Q).
\]
Start both arrays at $C_Q(a,k)$, computed by differences of prefix counts.
When adjoining $p$, let $\bar p$ be its inverse modulo $Q$. For $0\le d<p$
put
\[
 j_d=\fl{\frac{k+p-1-d}{p}},\qquad a_d=\bar p(a+d)\pmod Q.
\]
The first multiple of $p$ at or after $b$ is $b+d$ for some such $d$.
There are $j_d$ multiples in the window. After division by $p$ these
are consecutive integers starting in residue $a_d$. Division preserves
coprimality to $R$. Thus we can use the new bounds
\begin{align}
 \ell_{Rp}(a,k)&=\max\left(0,\ell_R(a,k)-\max_{0\le d<p} h_R(a_d,j_d)\right),\notag\\
 h_{Rp}(a,k)&=h_R(a,k)-\min_{0\le d<p}\ell_R(a_d,j_d). \label{anchor}
\end{align}
Then, in increasing order of $k$, raise the lower bound at $(a,k)$
to the maximum with the two entries at $(a,k-1)$ and $(a+1,k-1)$,
if present. In decreasing order lower the upper bound to the minimum
with entries at $(a,k+1)$ and $(a-1,k+1)$, if present. Each refinement
is window inclusion. Taking the minimum over $a$ of the lower bounds
and the maximum of the upper bounds yields $l_R(k)\le L_R(k)$
and $h_R^*(k)\ge U_R(k)$.

\topic{Storage and two checks}
The shorter windows on the right in \eqref{anchor} have length at most
$\ce{8700/19}=458$. Compute a separate array up to this length with all
residues together, cyclically. Use it for the two deletion terms in every
longer calculation, including when the outer length is itself short.
Both bounds remain valid independently. For the full range of lengths,
process the residues in consecutive blocks of 2048, with a shorter final
block. Omit a neighbour refinement when it crosses a block boundary.
The initial counts for the short array are below 250, as checked in the
scan, and the upper bounds never increase at a prime step. The full
counts are at most 8700.

For $k=pj+r$, $0\le r<p$, the first $r$ classes have $j+1$ entries
and the remaining $p-r$ classes have $j$. One implementation uses the
extrema on these two ranges separately. In the other, the maximum
in \eqref{anchor} is updated as $k$ increases. Only class $d=(k-1)\bmod p$
changes on going from $k-1$ to $k$, and its old bound cannot exceed its
new one. The minimum is updated as $k$ decreases, using class $k\bmod p$
on going from $k+1$ to $k$. At the initial upper endpoint $k=B_0$,
the minimum is formed from the $p$ values indexed by
$i=B_0,\ldots,B_0+p-1$, with $d=i\bmod p$ and length $\fl{i/p}$.
This initializes every class exactly once. The two implementations
agree for all $28(B_0+1)=243628$ triples of prime, lower and upper count.

\topic{Unbounded lengths}
With $\phi=\varphi(Q)=92160$ let
$E(t)=QC_Q(0,t)-\phi t$. It is $Q$-periodic and a scan over a period gives
$\min E=-1388280$ and $\max E=1296120$. Consequently
\[
 Q W_Q(k)\le \phi+2(\max E-\min E)<22Q,
 \qquad W_Q(k)\le21
\]
by integrality. At any prime step, irrespective of the initial residue,
\[
 W_{Rp}(k)\le W_R(k)+W_R(\fl{k/p}).
\]
Indeed, the deletion from a length $k+1$ window has at least
$L_R(\fl{k/p})$ points. From a length $k$ window it has at most
$U_R(\fl{k/p}+1)$ points.

Take integer bin endpoints $0,1,\ldots,B_0$. From $x=B_0$ repeatedly
append $x+\fl{x/768}$, stopping at the first endpoint $J\ge2^{60}$.
Each finite bin is $[x,y)$ and the last one is $[J,\infty)$.
Initialize the width bound to 21 on every bin. At each prime step
replace each finite bin value by its old value plus the maximum old value
on the bins intersecting $[\fl{x/p},\fl{(y-1)/p}]$. Double the last
bin value. It bounds all other values by induction. For $k<B_0$ take
the minimum with $h_R^*(k+1)-l_R(k)$ at initialization and after each
step, using the current modulus $R$. Finally take running maxima in
increasing bin order. This gives a nondecreasing majorant of $W_q$.

The calculation has 33726 bins. The last endpoint is
$J=1153133794854443013$ and the last value is $21\cdot2^{27}$.
We take $w$ to be these running maxima, extended constantly on each bin.
Thus $w(0)=1$ and $w(k)=1+\sum_{n\le k}\Delta_n$, with $24556$
positive increments $\Delta_n$ at bin endpoints $n\ge1$.
Only integer arithmetic has been used to construct this envelope.

\section{Directed evaluation and conclusion}\label{sec:eval}
Write $F(r)=\Prb(X_1X_2\le r)$. For $0<r\le1$ integrate
$2(1-x)\Prb(X_2\le r/x)$, splitting at $x=r$. This gives
\[
 F(r)=4r(-\log r-1)+2r^2(5/2-\log r),\qquad F(r)=1\quad(r\ge1).
\]
Consequently $R_w(s)=1+\sum_n\Delta_n F(s/n)$.
To evaluate $g(1)$, assign the jump at $n$ the coefficient
$\sum_{i,j}z_{ij}F(t_{ij}/n)$. In the sum, $t_{ij}\ge n$ contributes
$z_{ij}$. The remaining terms together have the form
\[
 (a+b\log n)/n+(c+d\log n)/n^2 .
\]
The contribution to $(a,b,c,d)$ from a pair with $t=t_{ij}<n$ is
$z_{ij}(-4t(\log t+1),4t,t^2(5-2\log t),2t^2)$.
Keep the coefficients until the next scale becomes active. Both
multipliers of $\log n$ are nonnegative. Using lower endpoints for
$\log t$ and upper endpoints for $\log n$, with coefficients rounded
up, gives $g(1)\le2.70779271652056$.

\topic{Four sums over the jumps}
For $j=1,2$ put
\[
 U_j(s)=\sum_{n>s}\Delta_n n^{-j},\qquad
 V_j(s)=\sum_{n>s}\Delta_n n^{-j}\log n.
\]
All these sums are tabulated in a single descending pass. The identity
\begin{equation}\label{suffix}
\begin{aligned}
 R_w(s)={}&w(\fl s)+4s\{V_1(s)-(1+\log s)U_1(s)\}\\
          &+s^2\{2V_2(s)-(2\log s-5)U_2(s)\}
\end{aligned}
\end{equation}
gives an upper bound by rounding $V_j$ up and $U_j,\log s$ down when
$s\ge42$. This covers every $s=t_{ij}(p+1)$ appearing in the
single-prime sum. In particular we obtain
\[
 \sum_{p\in\mathcal P}(A_* b_p-2\pi'_p)g(p+1)
 \le0.18583160521770 .
\]
For the second assertion of \eqref{data} start at $a=6750$ and use
$b=a+\fl{a/128}$ successively until $b\ge J$. If $U$ is the computed
upper endpoint for $R_w(a)$, the test is
\[
 U^9 b^5\le (148a)^9.
\]
Indeed $R_w(s)/s\le U/a$ for $a\le s\le b$. All $4213$ tests succeed.
At the final $b$ the bound $w(J)^9\le148^9 b^4$ takes care of the infinite tail.

\topic{Rounding}
Use integers and rational numbers throughout. Put $S=10^{38}$.
For $\log n$ remove powers of two to write $n=2^e v$, $1\le v<2$.
For $\log v$ and $\log 2$ put $z=(v-1)/(v+1)$, with $v=2$ in the latter
case. Round each of $2z^j/j$, $j=1,3,\ldots,97$, down to a multiple of
$1/S$. The remainder is bounded by $9/(4\cdot99\cdot3^{99})<1/S$.
Adding $50/S$ to the lower sum gives an upper endpoint. Subtract
opposite endpoints for logarithms of rational numbers.
For ninth roots of $r>0$ find the integer $a$ with
$a^9\le S^9r<(a+1)^9$ and use $a/S$ or $(a+1)/S$ as required.

In \eqref{suffix} round individual summands to multiples of $10^{-55}$
in the directions indicated. At the same precision round the product
$A_{100000}$ up and the prefix product in $\pi'_p$ down after each
new prime. The results include
\[
 A_{100000}\le0.99885024580629,\quad B_*\ge0.05093316783625,\quad
 X\le1.05306815175521 .
\]
In the independent computation the $g(1)$ bound is obtained by direct
summation. The single-prime sum is evaluated in the opposite order.
For each $n,t_{ij}$, split the primes according as $t_{ij}(p+1)<n$
or not. The first part uses prefix totals for the five functions
$1,h,h\log h,h^2,h^2\log h$ of $h=p+1$, with the net weights rounded up.
The second part has $F=1$. The power estimate is rechecked by monotonicity
of $R_w$ itself, comparing the right endpoint with the power at the left
on a different grid.

\topic{Main term}
For the constant in \eqref{means} a useful lower bound is
\[
 D_f\ge\sum_{n=1}^{500000}\frac{1}{n}-\log(500001)
   +\sum_{p\le139}\frac{\log p}{p-1}
   +\sum_{139<p\le42000}\left(\frac{\log p}{p-1}-\frac{\log(p+1)}p\right).
\]
Indeed $H_n-\log(n+1)$, with $H_n$ the harmonic sum, is increasing
and tends to Euler's constant. The discarded
terms are positive since $\log(1+1/p)<1/p$ and $\log p>1-1/p$.
Rounding down the harmonic terms and the combined prime terms gives
$D_f\ge5.06689001449011$. In the remaining terms of \eqref{shift}, use
an upper bound for $\log(2\tau)$ and lower bounds for $\log v$.
The shift before the charge is at least $7.416747097322$.
Consequently, by \eqref{fee},
\[
 \delta\ge7.416747097322-2.914780847724
         =4.501966249598>4.50 .
\]
This proves the first assertion. For the second, take
$N=\fl{x+h}-\fl x=h+O(1)$ and remove primes at most
$\max(139,\max_i z_i)$. The remaining primes avoid zero at every
prime used by the square before parity compression. These are all the
conditions used in the proof of the bound for $\mathcal A$.
Restoring $O(\sqrt h)$ primes and replacing $N$ by $h$ costs
$o(h/\log^2 h)$, absorbed by the strict margin. All estimates are
uniform in the real starting point $x$.

\section{Reproduction}
From \texttt{anc/reproduce/}, run \texttt{sh reproduce.sh} with
C++17 and Python~3. To compare the whole table and independently evaluate
the estimates, run \texttt{sh audit.sh}. Each script creates a new
working directory. The only shared numerical inputs are specified in
the text. In particular the second evaluation starts from its own
computed table and does not use any bound from the first evaluation.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Quantity & First calculation & Second calculation\\
\midrule
Short windows & Two running extrema & Two ranges of offsets\\
Long bins & Binary search & Moving indices\\
$g(1)$ & Grouped coefficients & All $78$ pairs per jump\\
$R_w(s)$ for $s\ge6750$ & Left endpoint, $4213$ intervals & Right endpoint, $2557$ intervals\\
Single-prime charge & Sums over later jumps & Sums over smaller primes\\
\bottomrule
\end{tabular}
\end{center}
The two calculations use different logarithm bounds. In the second,
each odd power in the series for $2\operatorname{arctanh} z$ is
generated by multiplying the previous scaled power by $z^2$ and rounding
down. With $0\le z\le 1/3$ the accumulated loss before division by the
odd index is at most $9/8$ units per power. Summing through index $119$
and allowing for the final divisions and the tail costs fewer than
$140$ units of $10^{-47}$ per series. The reported upper bounds on the
single-prime sum agree to thirteen decimal places.

\clearpage
\section{The companion Lean proof}
The Lean proof uses the same square, parity reduction and twelve
scales. The short-window inequalities are proved for every starting
class. The code works on blocks of classes and stores bounds as packed
integers. Reflection of a window about zero reduces the number of
starting classes to consider. The ensuing finite arithmetic differs from
the preceding two computations in the following ways.

\topic{A shorter list of increments}
Write $\widehat w$ for the nondecreasing upper bound used in Lean.
Its value at zero is one and it has $3451$ positive increments.
The inequalities $W_q(k)\le\widehat w(k)$ are proved directly.
An optional comparison with Section~\ref{sec:wheel} gives the same
$243628$ short-window rows and checks $w(x)\le\widehat w(x)$ at all
$33726$ bin starts $x$. This last comparison suffices everywhere since
$w$ is constant on each bin and $\widehat w$ is nondecreasing.
The power bound $R_{\widehat w}(s)\le148s^{4/9}$ is used from $s=42$
onward, so the analogue of $g(x)\le11.2x^{4/9}$ holds for $x\ge140$.

\topic{Grouping the primes}
Let $\widehat g$ denote the corresponding pooled function. For each
fixed $X_2>0$, the conditional distribution function of $X_1X_2$ is
$2y-y^2$ up to $y=1$ and is one thereafter, where $y$ is the argument
divided by $X_2$. This function is nondecreasing and concave for positive
arguments. Averaging, summing against nonnegative increments, and rescaling
show that $\widehat g$ has the same properties.
For each of $35$ consecutive groups of primes, round the nonnegative
weights $A_*b_p-2\pi'_p$ up to $d_p$ and put
$U=\sum d_p$, $V=\sum d_p(p+1)$. Jensen's inequality gives
\[
 \sum d_p\widehat g(p+1)\le U\widehat g(V/U)
 \le U\widehat g(j/100)\le U z/10^5 ,
\]
where $100V\le Uj$ and the final bound is checked at the listed pair
$(j,z)$. The rounded first moments and the separate lower bounds for
the saved fractional moment are computed with integers.

\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Bound used in the last step & Sections~4--6 & Lean proof\\
\midrule
Value at one, upper & $2.707793$ & $2.708001$\\
Euler product $X$, upper & $1.053100$ & $1.053080$\\
Removed moment $B_*$, lower & $0.050933$ & $0.050932$\\
Single-prime charge, upper & $0.185832$ & $0.186030$\\
Total charge, upper & $2.914780847724$ & $2.914974053196$\\
Shift before charge, lower & $7.416747097322$ & $7.415300000000$\\
\bottomrule
\end{tabular}
\end{center}
Subtracting the charge in the last column gives
$7.4153-2.914974053196=4.500325946804$.
In the source file \texttt{IPConclusion.lean}, the declaration
\texttt{sieve45003} gives both interval estimates with $4.5003$.
The combined declaration \texttt{interval\_pairing} gives them with
$4.44$ and $4.50$, and gives the strict diameter bound with $4.50$.
The two arithmetic programs and the comparison script play no role in
the Lean derivation. The source archive at \href{https://doi.org/10.5281/zenodo.25472569}{doi:10.5281/zenodo.25472569}
includes \texttt{anc/README.md}. Leck~0.5.6 checked the combined statement
locally with the Lean~4.36.0 kernel, using only \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}.

\topic{Review status}
AI systems developed the proofs, wrote the programs, formalized the results and drafted the paper. There has been no external peer review.

\end{document}